\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=23mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},pdftitle={A near-critical complexity bound for smooth binary words},pdfkeywords={Smooth words, factor complexity, Oldenburger-Kolakoski sequence, bispecial words}}
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\calC}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\sz}[2]{|#1|_{#2}}
\title{A near-critical complexity bound\\for smooth binary words}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let \(p(n)\) denote the number of all smooth words of length \(n\) over \(\{1,2\}\), and let \(\rho=\log 3/\log(3/2)\).
We prove \(p(n)=O(n^{\rho+1.63\times10^{-8}})\) in two ways. The first uses the uniform frequency estimate of Cassaigne and Henry; the second uses a finite signed-energy certificate on run cascades, independently of that estimate.
The argument groups complementary branches of the strong-bispecial tree and averages negative powers of their lengths. The linear frequency discrepancy cancels under this average, leaving a quadratic contribution to the exponent.
A conditional refinement using Rao's reported depth-\(33\) weighted cycle bound gives \(1.62\times10^{-8}\) in place of \(1.63\times10^{-8}\).
\end{abstract}
\section{The counting problem}

Write a finite word over \(\{1,2\}\) in maximal constant runs. If a run has length larger than two, its finite derivative is undefined. Otherwise its finite derivative is the list of run lengths, omitting a first or last entry equal to \(1\) at each end. If there is only one entry equal to \(1\), it is omitted just once. A word is \emph{smooth} if its successive finite derivatives are all defined until the empty word \(\eps\) is obtained. Denote the full language of such words by \(\calC\), and set
\begin{equation}\label{eq:countdef}
 p(n)=|\calC\cap\{1,2\}^{n}|,\qquad
 r=\frac32,\qquad \rho=\frac{\log 3}{\log r}.
\end{equation}
Every factor of the Oldenburger--Kolakoski sequence belongs to \(\calC\). We work with the full smooth language, independently of the question whether every smooth word occurs in that one sequence.

Bounds on \(p(n)\) were investigated by Weakley \cite{W} and Huang--Weakley \cite{HW}. Cassaigne and Henry \cite[Corollary~1.4]{CH} establish
\begin{equation}\label{eq:prior}
 p(n)=\Omega(n^\rho),\qquad p(n)=O(n^{\rho+0.00023}).
\end{equation}
Correia \cite{Correia}, in the public abstract of 8 December 2026, reports the exponent
\[
 \beta=1+\frac{\log2}{\log\lambda},\qquad
 \lambda=\frac32\frac{1-\alpha^2}{\sqrt{1+\alpha^2}},\qquad
 \alpha=\frac1{18750},
\]
for which \(\beta-\rho\approx1.79890076\times10^{-8}\).
His abstract explicitly identifies cancellation of the linear discrepancy by averaging reciprocal squared lengths; see also Paglino \cite[Section~1.4]{PagOdd}. Our first proof applies the corresponding paired-moment idea with a power tailored to the critical exponent. The second gives an independent signed-energy certificate. Paglino's existence theorem for the complexity exponent of the initialized sequence \cite{PagK} concerns a different counting function; his odd-alphabet result \cite{PagOdd} does not determine the mixed-alphabet exponent.

\begin{theorem}\label{th:main}
For the full smooth binary language,
\begin{equation}\label{eq:main}
 p(n)=O\bigl(n^{\rho+1.63\times10^{-8}}\bigr).
\end{equation}
\end{theorem}

The exponent here is an upper bound; \(\rho\) is the critical exponent in the conjectural complexity estimate. The key is to avoid charging every branch of the bispecial tree as though it had the largest possible length deficit. Instead, complementary branches have exactly opposite discrepancies at the next length update. Their pairing cancels the first-order term of a negative moment. The argument gives a quadratic loss in the exponent as a function of the uniform frequency tolerance (Section~\ref{sec:loss}). It concerns factor complexity, not the existence or value of a limiting letter frequency for the initialized Kolakoski sequence.

\section{The strong-bispecial tree}\label{sec:tree}

Let \(w=w_1\cdots w_m\) be smooth, and let \(P_i(w)\), \(i\in\{1,2\}\), be the word formed from alternating constant runs starting with \(i\), of lengths \(1,w_1,\ldots,w_m,1\). For example, \(P_1(2)=1221\) and \(P_2(2)=2112\). The finite derivative of each primitive is \(w\); the primitives are complements of one another and have the same length. Put
\begin{equation}\label{eq:tree}
 T_0=\{\eps\},\qquad
 T_{h+1}=\{P_i(w):w\in T_h,\ i=1,2\}.
\end{equation}
Because the initial letter of a primitive identifies \(i\) and its finite derivative identifies the parent, every vertex in \(T_h\) has a unique sequence of choices of length \(h\), so \(|T_h|=2^h\).

We recall the exact strong-bispecial count for the alphabet \(\{1,2\}\) from Cassaigne--Henry \cite[Definition~3.1 and proof of Proposition~3.1, case \(b=a+1\)]{CH}:
\begin{equation}\label{eq:count}
 p(n)=1+n+\sum_{h\ge0}\sum_{w\in T_h}(n-|w|-1)_+,
\end{equation}
where \(x_+=\max(x,0)\). In this case there are no weak bispecial words and the empty word is the only root of the strong-bispecial trees. The second finite difference of \(p\) counts the vertices of this tree by length; summing twice with \(p(0)=1,\ p(1)=2\) gives \eqref{eq:count}. In particular this is an identity for the entire finite smooth language and does not assume a conjecture about the language of the Kolakoski sequence.

The two primitive lengths depend on the parent only. For a finite word \(w\), write \(D(w)=\sz w2-\sz w1\). As each symbol denotes the length of a run in the primitive,
\begin{equation}\label{eq:primlength}
 |P_i(w)|=2+\sum_{j=1}^{|w|}w_j
         =2+r|w|+\frac12D(w).
\end{equation}
Also \(|P_i(w)|\ge |w|+2\). Thus every word in \(T_h\) has length at least \(2h\).

\section{Complementary averaging and a moment bound}\label{sec:moment}

Choose the primitive indices at successive steps by independent fair coin tosses and denote the resulting word at height \(h\) by \(W_h\). This is just uniform averaging on the finite set \(T_h\). Set
\begin{equation}\label{eq:variables}
 Y_h=|W_h|+4,\qquad
 t_h=\frac{|D(W_h)|}{3Y_h},\qquad
 M_q(t)=\frac{(1+t)^{-q}+(1-t)^{-q}}{2}
 \quad(q>0,\ 0\le t<1).
\end{equation}
The shift of four removes the constant in \eqref{eq:primlength}, giving
\begin{equation}\label{eq:length}
 Y_{h+1}=rY_h+\frac12D(W_h).
\end{equation}

\begin{lemma}[The paired moment identity]\label{lem:identity}
For all \(q>0\) and \(h\ge1\),
\begin{equation}\label{eq:moment}
 \E Y_{h+1}^{-q}
       =r^{-q}\E\!\left[Y_h^{-q}M_q(t_h)\right].
\end{equation}
\end{lemma}
\begin{proof}
Condition on the first \(h-1\) primitive indices. The word \(W_{h-1}\) is then fixed. Its two possible children have equal length, hence \(Y_h\) is fixed, and opposite discrepancies, hence \(t_h\) is fixed. By \eqref{eq:length} the two (possibly equal) values of \(Y_{h+1}\) are \(rY_h(1+t_h)\) and \(rY_h(1-t_h)\), regardless of the \((h+1)\)-st primitive index. Taking the conditional average and then the full average proves \eqref{eq:moment}. It is the bit producing \(W_h\), not the next bit, which must be averaged.
\end{proof}

\begin{lemma}[Transfer to complexity]\label{lem:transfer}
Suppose that some \(d<1\) satisfies \(t_h\le d\) for every word in \(T_h\) for all sufficiently large \(h\). If
\begin{equation}\label{eq:criterion}
 2r^{-q}M_q(d)<1,
\end{equation}
then \(p(n)=O(n^{1+q})\).
\end{lemma}
\begin{proof}
The derivative of \(M_q(t)\) is nonnegative for \(t\ge0\), since
\begin{equation}\label{eq:monotone}
 M_q'(t)=\frac q2\bigl((1-t)^{-q-1}-(1+t)^{-q-1}\bigr).
\end{equation}
Let \(A_h=2^h\E Y_h^{-q}\). By Lemma~\ref{lem:identity}, for all sufficiently large \(h\),
\begin{equation}\label{eq:geometric}
 A_{h+1}\le \lambda A_h,\qquad
 \lambda=2r^{-q}M_q(d)<1.
\end{equation}
The initial terms are finite, so \(K=\sum_{h\ge0}A_h<\infty\). For every summand of \eqref{eq:count} and \(n\ge1\),
\begin{equation}\label{eq:summand}
 (n-|w|-1)_+\le \frac{n(n+4)^q}{(|w|+4)^q}.
\end{equation}
Indeed, when the summand is nonzero we have \(|w|<n\), and otherwise the inequality is automatic. Summing \eqref{eq:summand} and using uniformity on each \(T_h\), we obtain
\begin{equation}\label{eq:bound}
 p(n)\le1+n+K n(n+4)^q=O(n^{1+q}).
\end{equation}
This establishes the claimed transfer.
\end{proof}

\section{The quadratic exponent loss}\label{sec:loss}

Put \(q_0=\log 2/\log r=\rho-1\), and write \(q=q_0+\delta\), with \(\delta>0\). The criterion \eqref{eq:criterion} is equivalent to
\begin{equation}\label{eq:test}
 \log M_q(d)<\delta\log r.
\end{equation}
The function \(M_q\) is even, so its derivative vanishes at zero. Applying Taylor's theorem with a uniform second-derivative bound on \([-d,d]\), and using \(\log x\le x-1\) for \(x>0\), gives
\begin{equation}\label{eq:taylor}
 \log M_q(d)\le M_q(d)-1
 \le \frac{q(q+1)}2(1-d)^{-q-2}d^2.
\end{equation}
For every fixed \(\eta>0\), choosing
\begin{equation}\label{eq:loss-asymptotic}
 \delta=\left(\frac{q_0(q_0+1)}{2\log r}+\eta\right)d^2
\end{equation}
satisfies \eqref{eq:test} for all sufficiently small positive \(d\): after dividing \eqref{eq:taylor} by \(d^2\), its right-hand side tends to \(q_0(q_0+1)/2\). This is the quadratic exponent loss. The strict inequality is required for the geometric bound \eqref{eq:geometric} to imply summability; this calculation does not decide the exact critical exponent.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The full-language frequency estimate of Cassaigne and Henry \cite[Proposition~5.1]{CH}, based on the work of Nilsson \cite{Nil} and Rao \cite{Rao}, states
\begin{equation}\label{eq:frequency}
 \liminf_{\substack{w\in\calC\\ |w|\to\infty}}
       \frac{\sz w2}{|w|}>\frac12-0.00008.
\end{equation}
Complementation preserves smoothness, so the same strict asymptotic lower bound holds for \(\sz w1/|w|\). Consequently \(|D(w)|/|w|<0.00016\) for all sufficiently long \(w\in\calC\). Since \(|W_h|\ge2h\), the uniform eventual bound
\begin{equation}\label{eq:tol}
 t_h\le\frac{0.00016}{3}=\frac1{18750}
\end{equation}
holds.

Take \(\delta=163/10^{10}\), \(B=18750\) and \(d=1/B\). We give rational bounds to ensure that rounding cannot affect the strict inequality \eqref{eq:test}. For \(u=(x-1)/(x+1)\), \(x>1\), the expansion
\begin{equation}\label{eq:logseries}
 \log x=2\sum_{j\ge0}\frac{u^{2j+1}}{2j+1}
\end{equation}
has positive terms. At \(x=2\), the tail after four terms is bounded by \(2u^9/[9(1-u^2)]\), so those four terms and this bound give the upper inequality below. At \(x=r\), the first three terms give the lower inequality:
\begin{equation}\label{eq:logbounds}
 \log2<\frac{1733}{2500},\qquad
 \log r>\frac{152}{375}+\frac{2}{5^6}.
\end{equation}
Their ratio gives \(q=q_0+\delta<171/100\). As \(q+2<4\), \eqref{eq:taylor} gives
\begin{equation}\label{eq:gate}
 \log M_q(1/B)
 \le\frac{46341B^2}{20000(B-1)^4}
 <\frac{163}{10^{10}}\frac{152}{375}
 <\delta\log r.
\end{equation}
The middle inequality is an exact rational inequality. For clarity, on multiplying by its positive denominators, the difference of the right and left numerators is
\begin{equation}\label{eq:cert-main}
 152\cdot163\cdot20000(B-1)^4
 -375\cdot10^{10}\cdot46341B^2
 =137228545200336495520000>0.
\end{equation}
Thus Lemma~\ref{lem:transfer} applies, and \(1+q=\rho+163/10^{10}\) gives \eqref{eq:main}.
\end{proof}

% SPDX-License-Identifier: CC-BY-4.0
\section{An independent bound from averaged discrepancy}\label{sec:energy}
The first proof uses a strong pointwise frequency estimate. A different proof reaches
the same exponent by controlling the \emph{mean square} discrepancy of descendants.
In particular, it needs only a weaker pointwise estimate. We describe the two finite
certificates and the transfer argument, so that the arithmetic tests involved in
this alternative do not stand for an unproved frequency hypothesis.

\subsection{Run cascades and a coarse bound}
Let \(E_b(w)\) be the expansion with no added end runs: the first run has
letter \(b\in\{1,2\}\), and successive runs have lengths prescribed by \(w\).
For \(s\in\{1,2\}^k\) write \(C_k(s,w)=(s\cdot w,V_s(w))\) for the
cascade of \(k\) expansions, where the coordinates of \(s\) are ordered
from input to output. Here \(s\cdot w\) is the vector of next run letters,
and \(V_s(w)\) is the output. At every layer the next letter flips once per
consumed input letter. Thus
\begin{equation}\label{eq:cascade}
 V_s(uv)=V_s(u)V_{s\cdot u}(v),\qquad
 s\cdot(uv)=(s\cdot u)\cdot v .
\end{equation}
The map \(s\mapsto s\cdot w\) is a permutation for each fixed \(w\):
the first exit letter determines the first starting letter, hence the first
output, and one recovers the other starting letters inductively. In particular,
uniform averaging over phases is invariant under reading a fixed word.

We shall use the following coarse discrepancy estimate, which has its own
finite certificate:
\begin{lemma}\label{lem:coarse}
There is a constant \(C\) such that every finite smooth word \(w\) satisfies
\begin{equation}\label{eq:coarse}
 400|D(w)|\le |w|+C.
\end{equation}
Consequently \(t(w)=|D(w)|/(3Y(w))\le1/1100\) on all sufficiently high
levels of the strong-bispecial tree.
\end{lemma}
\begin{proof}
For the depth-\(16\) cascade define
\(c(s,u)=400D(V_s(u))-|V_s(u)|\). The first finite certificate is a function
\(x:\{1,2\}^{16}\to\{0,\dots,10963\}\). For each of the \(2^{16}\)
starting phases and each smooth input of length \(14\), there is a
nonempty prefix \(u\) of length at most \(14\) such that
\begin{equation}\label{eq:cut}
 c(s,u)+x(s\cdot u)\le x(s).
\end{equation}
The check uses a binary prefix tree: a branch may be discarded only when
its prefix is not smooth (tested by the finite derivative); every surviving
branch at depth \(14\) must have satisfied \eqref{eq:cut} at some
positive depth. The two transitions at each phase are evaluated from
\eqref{eq:cascade}, including the actual terminal phase. The finite check
passes for all \(2^{16}\) initial phases. The certificate and its exact
finite verification data accompany the article; these tests concern the full
smooth input language, not a sample of one infinite sequence.

Iterating \eqref{eq:cut} along any smooth input is legitimate because every
factor of a smooth word is smooth. Charge is additive under
\eqref{eq:cascade}; the potential telescopes. The final suffix of length
less than \(14\) produces at most \(14\cdot2^{16}\) letters. Its charge is
at most \(400\cdot14\cdot2^{16}\). Hence the entire output has charge bounded
by \(10963+400\cdot14\cdot2^{16}\).
Every finite smooth word is a depth-\(16\) cascade output of a smooth word
with at most \(2^{16}-1\) extra letters at each end. Indeed, at one derivative
only an initial or terminal run of length one can be removed; under expansion
any previous end error at most doubles. Induction gives this bound.
Adding the two end contributions proves the upper signed bound in
\eqref{eq:coarse}, with
\[
 C=10963+400\cdot14\cdot2^{16}+800(2^{16}-1).
\]
Complement the word to obtain the lower signed bound. Finally
\(1/(3\cdot400)<1/1100\) and every vertex on level \(h\) has length at least
\(2h\).
\end{proof}

\subsection{A signed residual with small energy}
For a word \(v=v_1\cdots v_m\) set
\begin{equation}\label{eq:fold}
 g(v)=\sum_{\substack{1\le j\le m\\v_j=1}}
       (-1)^{|v_1\cdots v_{j-1}|_2},\qquad
 \sigma(v)=(-1)^{|v|_2}.
\end{equation}
These satisfy \(g(uv)=g(u)+\sigma(u)g(v)\) and
\(\sigma(uv)=\sigma(u)\sigma(v)\).
For a real function \(P\) on the phase set define
\begin{equation}\label{eq:residual}
 R_P(s,w)=g(V_s(w))+\sigma(V_s(w))P(s\cdot w)-P(s).
\end{equation}
Let \(\|f\|_2\) denote the square root of the mean of \(f^2\) over
all phases, at the indicated cascade depth.

\begin{lemma}[Finite energy certificate]\label{lem:certificate}
At depth \(k=27\) there is a function \(P\) with \(|P(s)|\le4096\)
for every phase, for which
\begin{equation}\label{eq:letterenergy}
 \|R_P(\cdot,1)\|_2\le24,
 \qquad \|R_P(\cdot,2)\|_2\le48.
\end{equation}
\end{lemma}
\begin{proof}
The second finite certificate specifies \(P(s)=20d(s)-160\), with
\(d(s)\in\{0,\ldots,15\}\), indexed by the \(27\) phase bits (input-side bit
least significant). This gives \(|P(s)|\le160\), in particular the asserted
bound. For a fixed input letter \(a\), put \(e_a(s)=8 R_P(s,a)\), an integer.
The complete squared sums are
\[
\begin{array}{c|r|r}
 a&\displaystyle\sum_{s\in\{1,2\}^{27}}e_a(s)^2&
         64\cdot2^{27}(24a)^2\\ \hline
 1&4\,828\,407\,206\,336&4\,947\,802\,324\,992\\
 2&15\,713\,640\,089\,728&19\,791\,209\,299\,968
\end{array}
\]
The data consist of \(2^9\) columns of \(2^{18}\) four-bit entries, with
one and the same grid used at the source and destination of every transition.
For clarity, the integer sum can be checked as follows. For each low phase
\(i\), expand the singleton letter through its first nine layers, obtaining
an output word and a destination low phase. Feed that word at each
of the \(2^{18}\) high phases through the remaining eighteen layers. Evaluate
\eqref{eq:fold} at the output and use the destination entry in
\eqref{eq:residual}. Sum the squared integers over the high phases, then
over all low phases. The underlying recursion is \eqref{eq:cascade}
and the concatenation law for \((g,\sigma)\); the resulting check includes all
\(2^{27}\) phases for each letter. No approximation of a sum or a
sampling estimate is needed. The two strict integer inequalities give
\eqref{eq:letterenergy} by division by \(64\cdot2^{27}\).
\end{proof}

By \eqref{eq:cascade} and \eqref{eq:fold},
\begin{equation}\label{eq:twisted}
 R_P(s,uv)=R_P(s,u)+\sigma(V_s(u)) R_P(s\cdot u,v).
\end{equation}
Multiplication by a sign preserves the square and the phase permutation
preserves the mean. The triangle inequality in the finite Euclidean norm,
applied iteratively, yields
\begin{equation}\label{eq:wordenergy}
 \|R_P(\cdot,w)\|_2\le1+24\bigl(|w|+|w|_2\bigr).
\end{equation}
(The extra \(1\) is harmless.) This holds for every word, without a
smoothness hypothesis, and includes the actual state path of each input.

\subsection{From energy to descendant moments}
Let \(\mathbb E_{j,w}\) denote uniform averaging over the \(2^j\)
descendants obtained by applying \(j\) padded primitives to \(w\).
We need to estimate the signed discrepancy after two further expansions.
Writing \(\chi(1)=-1\), \(\chi(2)=1\), direct summation over runs gives
\[
 4D(E_y(E_x(v)))=3(\chi(y)-\chi(y'))+2\,\eta\,g(v),
\]
where \(y'\) is the next letter after expanding \(E_x(v)\) with starting
letter \(y\), and \(\eta=1\) if \(x=y\) and \(-1\) otherwise. To
verify the identity, check a single input letter: a letter \(1\) contributes
its signed term, while a letter \(2\) switches the sign for the next input.
Concatenation cancels the intermediate endpoint term and gives the displayed
identity for all lengths. Thus the absolute discrepancy is at most
\(|g(v)|/2+3/2\).

For a padded expansion the two added end runs can be absorbed into the
end error. If the total end length before a step is \(L\), it is at most
\(2L+2\) afterwards. The two choices of padding give opposite starting
letters for the interior, irrespective of the previous left end. After
\(k\) such steps, the interior phases are therefore uniformly averaged.
Combining the bound for two further expansions with the endpoint recurrence
gives
\[
 \bigl(\mathbb E_{k+2,w}D(v)^2\bigr)^{1/2}
 \le \tfrac12\|g(V_{\cdot}(w))\|_2+2^{k+2}\cdot2+2 .
\]
Here and below \(v\) denotes the random padded descendant.
By \eqref{eq:residual}, the bounded potential contributes at most \(8192\)
to the absolute difference between \(g\) and \(R_P\).
Taking \(k=27\) in \eqref{eq:wordenergy} yields
\begin{equation}\label{eq:descenergy}
 \bigl(\mathbb E_{29,w}D(v)^2\bigr)^{1/2}
 \le \frac{1+24(|w|+|w|_2)}2+4096+1\,073\,741\,826 .
\end{equation}
For \(t(w)\le1/1100\), we have
\(24(|w|+|w|_2)=36|w|+12D(w)\le(361/10)Y(w)\).
On all sufficiently high levels (in particular \(h\ge10^{10}\) as well
as the tail in Lemma~\ref{lem:coarse}), \(Y(w)\ge2\cdot10^{10}\).
Consequently \eqref{eq:descenergy} implies
\begin{equation}\label{eq:tailenergy}
 \mathbb E_{29,w} D(v)^2\le\bigl((37/2)Y(w)\bigr)^2.
\end{equation}

We now retain the original negative-moment weights. Let
\(q=q_0+163/10^{10}<171/100\). By Lemma~\ref{lem:coarse} every descendant
under consideration has \(t(v)\le1/1100\); the padded length recurrence
\eqref{eq:length} gives
\[
 124000Y(w)\le Y(v)\le132000Y(w),
\]
using the exact comparisons of \((r(1\pm1/1100))^{29}\) with the two
integers. In the Taylor estimate \eqref{eq:taylor} one may use the bound
\[
 M_q(t)-1\le(233/100)t^2\qquad(0\le t\le1/1100).
\]
Indeed \(q(q+1)(1-1/1100)^{-4}/2<233/100\).
With \(F=(132000Y(w))^{-q}\), the weights satisfy
\(F\le Y(v)^{-q}\le (132/124)^2F\). Applying \eqref{eq:tailenergy} gives
\begin{align}
 \mathbb E_{29,w}\!\left[Y(v)^{-q}(M_q(t(v))-1)\right]
 &\le F\left(\frac{132}{124}\right)^2
       \frac{233}{100}\left(\frac{37}{6\cdot124000}\right)^2\notag\\
 &\le F\,\frac{655}{10^{11}}
 \le\frac{655}{10^{11}}\mathbb E_{29,w}Y(v)^{-q}.
 \label{eq:slack}
\end{align}
All constant comparisons in this inequality are rational.

Average \eqref{eq:slack} over the ancestral level, then use the paired
moment identity from Section~\ref{sec:moment}. For all sufficiently high
levels, the mass \(A_h=2^h\mathbb E Y_h^{-q}\) obeys
\[
 A_{h+1}\le 2r^{-q}(1+655/10^{11})A_h .
\]
This factor is strictly less than one, since
\[
 \log(1+655/10^{11})\le655/10^{11}
 <\frac{163}{10^{10}}\frac{152}{375}
 <\frac{163}{10^{10}}\log r .
\]
Thus \(\sum_h A_h<\infty\), and the counting argument of
Lemma~\ref{lem:transfer} proves Theorem~\ref{th:main} again. This proof
uses the coarse cut certificate, the two energy sums, and the exact
moment transfer; it does not require \eqref{eq:frequency} or Rao's reported
depth-\(33\) cycle bound.

\section{A refinement using the reported cycle bound}\label{sec:rao}

The first proof of Theorem~\ref{th:main} uses the stated frequency proposition as its input. A slightly stronger numerical bound follows by using a particular computational value reported in Rao's table \cite[\S1.1, row \(33\)]{Rao}. We make explicit the additional assumption and the uniform passage from an infinite smooth sequence to its finite factors.

\begin{corollary}\label{cor:rao}
Assuming the reported depth-\(33\) weighted maximal cycle ratio
\begin{equation}\label{eq:f}
 f=\frac{13815783}{27627163}
\end{equation}
bounds the fraction of the counted letter on every cycle of Rao's transducer \(T^{33}\), one has
\begin{equation}\label{eq:refined}
 p(n)=O\bigl(n^{\rho+1.62\times10^{-8}}\bigr).
\end{equation}
\end{corollary}
\begin{proof}
Every finite smooth word is a factor of an infinite smooth sequence by Cassaigne--Henry \cite[Theorem~1.5]{CH}. Every infinite smooth sequence is read as the output of an infinite path in the iterated run transducer \(T^{33}\), allowing the initial phases \cite[\S1]{Rao}. The basic transducer has two states and emits at most two letters per transition. Its \(33\)-fold composition has at most \(2^{33}\) states and emits at most \(2^{33}\) letters per transition.

Consider a factor of length \(m\) in any such output. Removing at most two partial transitions, delete closed subpaths from the intervening finite state path until it has no repeated vertex. The remaining simple path has at most \(2^{33}-1\) transitions. The total contribution of this path and the two partial transitions has length at most \((2^{33}+1)2^{33}\), independently of \(m\), the initial phases and the sequence. Every removed cycle contributes at most \(f\) times its output length to the counted letter by the hypothesis. Therefore the counted letter has frequency at most \(f+O(1/m)\), uniformly over all finite smooth words. Complement closure yields the same bound for the other letter.

It follows that
\begin{equation}\label{eq:rao-tol}
 \limsup_{\substack{w\in\calC\\ |w|\to\infty}}
 \frac{|D(w)|}{3(|w|+4)}
 \le \frac{2f-1}{3}
 =\frac{4403}{3\cdot27627163}
 <\frac1{18800}.
\end{equation}
The strict last inequality shows that eventually \(d=1/18800\) is a uniform bound. Use \(B=18800\), \(\delta=162/10^{10}\) in \eqref{eq:gate} with \(162\) in place of \(163\). As in \eqref{eq:cert-main}, the integer difference is
\begin{equation}\label{eq:cert-rao}
 152\cdot162\cdot20000(B-1)^4
 -375\cdot10^{10}\cdot46341B^2
 =87069823397513196480000>0.
\end{equation}
Lemma~\ref{lem:transfer} again gives \eqref{eq:refined}.
\end{proof}

The numerical optimization for \(T^{33}\) is taken from the reported table, not independently recomputed here. The first proof uses the weaker frequency constant in \eqref{eq:frequency}; the refinement uses the same quadratic reduction. The independent proof in Section~\ref{sec:energy} needs neither of these stronger frequency inputs.

\smallskip\noindent\textit{Acknowledgement.}
The authors used ChatGPT to assist with this research.

\end{document}